\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{035}
\newcommand{\PLversion}{1.0.0}
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\definecolor{sky}{HTML}{D4E5F5}
\definecolor{mint}{HTML}{CDE8DE}
\definecolor{cream}{HTML}{F9E8B8}
\definecolor{rose}{HTML}{FADCD3}
\definecolor{lilac}{HTML}{E3DFF7}
\fi
\ifdefined\XeTeXversion
\DeclareFontFamily{TU}{plcode}{}\DeclareFontShape{TU}{plcode}{m}{n}{<-> "[lmmono10-regular]"}{}
\fi

\newcommand{\band}[4]{\leavevmode\begingroup\setlength{\fboxsep}{0pt}\PLbox{#1}{\makebox[#2]{\rule[-6.5pt]{0pt}{19pt}\PLpaint{#3}{#4}}}\kern-.35pt\PLpaint{white}{\rule[-6.5pt]{.35pt}{19pt}}\endgroup}
\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\PLpaint{sea}{#1}}\enspace}
\newcommand{\nn}{\mathbb N}

\newcommand{\lost}{\mathrm P}
\newcommand{\won}{\mathrm N}
\newcommand{\head}[1]{\PLpaint{sea}{\textbf{#1}}}
\newcommand{\code}[1]{\mbox{\texttt{#1}}}

\newcommand{\minus}{\mathbin{\backslash}}
\newcommand{\pairbar}[2]{\band{#1}{45pt}{black}{#2}}
\newcommand{\startpg}[1]{\clearpage\section{#1}}
\hypersetup{
  pdftitle={Winning Openings for Chomp on Interval-Generated Numerical Semigroups},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={An exact classification of first moves for every positive offset, with a sharp common threshold at even offsets from six onwards},
  pdfkeywords={Chomp, numerical semigroups, winning strategies}}
\title{Winning Openings for Chomp on\\Interval-Generated Numerical Semigroups}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We determine all winning first moves in Chomp on the numerical semigroup
generated by \([a,2a-c]\) for \(1\le c<a\) and \(a\ge4c-3\).
For each even \(c\ge6\), this is the least common threshold for
both parities of \(a\), even for deciding the winner. The eventual parity prediction of Garc\'{i}a-Marco
and Knauer holds exactly for odd offsets and for \(c=2,4\).
For even \(c\ge10\), an odd \(a\) gives a progression of \(c/2-1\)
wins, whereas an even \(a\) gives two wins separated by \(a-1\).
We reduce the game to smaller boards by recording when a move outside
the retained region wins. The proof includes a formal verification in Lean.
\end{abstract}
\PLsubjects{Chomp, numerical semigroups, winning strategies}{91A46, 20M14}

\section{The classification}
Let \(S=\langle a,a+1,\ldots,2a-c\rangle\) consist of all finite
sums of these integers, including the empty sum. A move at a remaining
point \(x\) erases all remaining points in \(x+S\). The player who
takes zero loses. We suppress zero and call the other points safe.
A winning opening leaves the opponent without a winning strategy.

\begin{theorem}\label{thm:main}
For \(1\le c<a\) and \(a\ge4c-3\), Table~\ref{tab:main} gives
all winning openings. For each even \(c\ge6\) the second player
wins at \(a=4c-4\).
\end{theorem}

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.26}
\caption{All winning openings. Both progressions have step two. The symbol
\(\varnothing\) denotes a second-player win.}
\label{tab:main}
\vspace{5pt}
\begin{tabular}{@{}lll@{}}
\hline
\head{Offset \(c\)}&\head{Odd \(a\)}&\head{Even \(a\)}\\
\hline
Odd & \(a,a+2,\ldots,2a-c\) & \(\varnothing\)\\
\(2,4\)&\(\varnothing\)&\(\varnothing\)\\
\(6\)&\(11a-8\)&\(16a-26\)\\
\(8\)&\(\varnothing\)&\(15a-33,\ 16a-34\)\\
Even, \(c\ge10\)&\(15a-2c-2,\ldots,15a-c-6\)&\(15a-4c-1,\ 16a-4c-2\)\\
\hline
\end{tabular}
\end{table}

Garc\'ia-Marco and Knauer~\cite[Conjecture 8.1]{gmk} proposed that
for each fixed \(c\), the first player eventually wins precisely when
both \(a\) and \(c\) are odd. Every even \(c\ge6\) violates this
prediction at \emph{every} even size in the table. This also proves
sharpness, since \(4c-4\) is even.

\clearpage
\section{Related work and the role of the offset}\label{sec:scope}
A fixed offset fixes the distance from the last generator to \(2a\).
As \(a\) increases the number \(a-c+1\) of generators grows with it.
Theorem~\ref{thm:main} also allows the offset to grow, up to
\(\lfloor(a+3)/4\rfloor\). Thus a single inequality covers a
two-parameter family of games.

\topic{From one counterexample to a classification.}
The computations in~\cite{examples} resolved twenty-two cases left
by a bounded search. At offset six the family in~\cite{counterexample}
gives the winning opening \(11a-8\) for odd \(a\ge39\). One such
infinite family suffices to refute the conjecture. It leaves three
questions. Which other offsets violate the prediction? How large must
\(a\) be? Can different opening moves win in the same game?

\topic{Additional cases of Theorem~\ref{thm:main}.}
At six, \(11a-8\) is the unique win for every odd \(a\ge15\).
For even \(a\ge22\) the unique win is \(16a-26\).
At eight the first player wins only in the even column of the table.
From ten onwards the winner has the particularly short description
\[
 \text{first player wins}\quad\Longleftrightarrow\quad
 c\text{ is even or }a\text{ is odd}.
\]
The opening lists still distinguish the two parities of \(a\).
For odd \(a\) and even \(c\ge10\) the progression in
Table~\ref{tab:main} holds already for \(a\ge3c+1\).
At the preceding odd size the whole progression changes
(Section~\ref{sec:odd}). The threshold \(4c-3\) is for both
parities together.

\topic{How the proof works.}
One winning point rules out its strict successors in the semigroup
order. For two odd parameters, two endpoint wins suffice to rule out
every longer sum. The difficult wins for even \(c\) occur much
farther along the board. In those cases we move the origin forward
in stages. At each stage we keep a test for the existence of an
earlier winning move. The test can depend on a small set of individual
points and on the parities of several intervals. A move in an omitted
strip can be legal on the original board. Applying the test after such
a move can give an incorrect answer even when all the parities are right.

Sections~\ref{sec:reduce}--\ref{sec:sharp} give the tests and show
how they yield progressions, isolated wins and losses.
Section~\ref{sec:finite} explains how to check infinite families of
positions at a fixed offset. The proof in Lean supplies the complete
case divisions, including the reductions used below. We identify
the relevant statements in the \hyperref[sec:verify]{verification section}.

\topic{A comparison with arbitrary semigroups.}
With no restriction on the generating set, deciding the winner
from a full gap table is PSPACE-hard~\cite{hardness}. Here the
gaps comprise at most two intervals. This restriction is what
lets us describe all survivors using a prefix below the move
and the elements of the semigroup in two intervals above it.

\startpg{Three consecutive sizes at offset ten}\label{sec:example}
At \(c=10\) the second player wins at \(a=36\). Increasing \(a\)
to 37 gives four winning openings, \(533,535,537,539\).
At \(a=38\) only \(529,566\) win. The first win has moved
\emph{down} by four as the smallest generator increased by one.

\topic{The board after a move.}
All intervals have integer endpoints. In the range of the theorem,
two generators sum to every integer in \([2a,4a-2c]\), which contains
\([2a,3a)\). Adding copies of \(a\) gives
\begin{equation}\label{eq:sg}
 S=\{0\}\cup[a,2a-c]\cup[2a,\infty).
\end{equation}
Thus after a safe opening \(x\) the surviving positive points are
the smaller positive elements of \(S\), together with the elements of \(S\)
in
\[
 [x+1,x+a-1]\qquad\text{and}\qquad[x+2a-c+1,x+2a-1].
\]
There are \(x-1\) positive survivors, together with zero. Indeed,
up to a sufficiently large \(M\), the difference between the counts
for \(S\) and \(x+S\) equals the count for \(S\) in \((M-x,M]\),
which is \(x\). Every play therefore ends.

\begin{figure}[ht]
\centering
\small
\begin{tabular}{@{}l@{}}
Opening \(533\), with \(S=\{0\}\cup [37,64]\cup[74,\infty)\)\\[4pt]
\band{hot}{37pt}{white}{533}%
\band{mint}{139pt}{black}{534--569}%
\band{rose}{113pt}{black}{570--597}%
\band{sky}{79pt}{black}{598--606}%
\band{rose}{55pt}{black}{\(607+\)}\\[4pt]
\makebox[37pt]{}\makebox[139pt]{36 survive}\makebox[113pt]{28 erased}\makebox[79pt]{9 survive}\makebox[55pt]{erased}
\end{tabular}
\caption{The two intervals of gaps in \(S\) translated by \(533\), with all integers
classified from the opening onwards. The 487 smaller safe points also survive.
Widths are schematic.}
\label{fig:holes}
\end{figure}

\topic{An exclusion that works at every scale.}
Write \(x\preceq y\) if \(y-x\in S\). If \(x\) wins and \(x\prec y\),
then \(y\) loses to \(x\). Indeed \(y+S\subseteq x+S\), so playing
both erases exactly what \(x\) erases alone. Consequently winning moves
are pairwise incomparable. In Figure~\ref{fig:holes} this excludes
\(570,\ldots,597\) and everything from \(607\) on as alternative openings.
It says nothing about \(534\) or \(606\).

\topic{A test in the original game.}
Opening \(534\) loses to \(504\) or \(531\).
After \(533\), an attack at \(606\) has the unique winning answer \(605\).
Here \(606-533=73\) is the largest gap of \(S\).
The independent calculation on page~\pageref{sec:verify} checks each of these
statements by deletion on integers.

The history matters. At \((3,1)\) both 3 and 5 win initially.
After \(4,6\) they both remain playable but neither wins.

\startpg{The odd generators}\label{sec:pair}
Take \(a,c\) odd and put \(k=a-c\). This entry of Table~\ref{tab:main}
follows by hand. After opening at \(a+i\),
\(0\le i\le k\), the positive remainder consists of four half-open intervals
by~\eqref{eq:sg}. More explicitly,
\begin{equation}\label{eq:ports}
\begin{aligned}
 U&=[a,a+i),&V&=[a+i+1,2a-c+1),\\
 W&=[2a,2a+i),&Z&=[3a+i+1-c,3a+i).
\end{aligned}
\end{equation}
We use pairs of incomparable points. If every pair erases whole pairs
when played together, the second move in each pair is always legal
and restores a union of pairs. Finiteness proves the win.

\topic{Even \(i\).}
All four lengths \(i,k-i,i,c-1\) are even. Pair successive
points from the left in each interval. Apart from themselves, \(x,x+1\)
erase
\begin{equation}\label{eq:adj}
 {}[x+a,x+2a-c+2)\ \cup\ [x+2a,\infty).
\end{equation}
A boundary of this union internal to a paired interval must have the
parity of its left endpoint. For a pair in \(U\), the only possible
internal boundaries are \(x+a\) in \(W\) and \(x+2a\) in \(Z\).
For \(V\) it is \(x+2a-c+2\) in \(Z\), and for \(W\) it is
\(x+a\) in \(Z\). Each parity agrees. Thus \(a+i\) wins.

\topic{Odd \(i\ge c\).}
Reply at \(2a\), clearing \(Z\). Pair \(a\) with \(a+i+1\),
and pair the remaining points consecutively within each interval.
The exceptional pair clears \(W\). Other pairs reaching \(W\)
start at an even point in \(U\), so their cuts start at an odd point,
as does the remainder of \(W\).

\topic{Odd \(i<c\).}
Reply at \(3a\), which belongs to \(Z\). Reserve \(a\) and
\(J=[a+c-1,2a-c]\). Pair \(2a\) with \(3a-1\), and pair
successive points separately in
\[
\begin{gathered}
 {}[a+1,a+i),\quad [a+i+1,a+c-1),\quad [2a+1,2a+i),\\
 {}[3a+i+1-c,3a-1),\quad [3a+1,3a+i).
\end{gathered}
\]
The five lengths are even. By~\eqref{eq:adj} the adjacent pairs cut
only at pair boundaries and miss both \(2a,3a-1\).
That special pair clears the last interval and misses the others.
At the first attack on the reserve, play \(a\) against any member of
\(J\), or any member of \(J\) against \(a\). Together they clear
everything from \(2a\) on, leaving an even antichain.

\topic{Larger moves.}
Both endpoint generators win. In any longer sum replace two terms
\(a+u,a+v\) by \(a,a+u+v\) if \(u+v\le k\), and otherwise by
\(a+k,a+u+v-k\). An endpoint now precedes the sum. This gives the
exclusion by Section~\ref{sec:example}.

\startpg{When the last move is enough}\label{sec:fixed}
Could the other rows of Table~\ref{tab:main} have equally short
pairing strategies? Fix the parameters and, for the first player, the
opening. A \emph{fixed response} uses one function \(f(x)\) of the
opponent's last move on every turn. For instance after \(533\),
the attacks \(103\) and \(104\) both have the unique winning reply
\(38\). Playing \(103,38\) leaves \(104\) available without its reply.

\begin{theorem}\label{thm:fixed}
In the range of Theorem~\ref{thm:main}, a winning opening admits
fixed responses precisely in the odd \(a\), odd \(c\) case. On the
initial board the second player wins by fixed responses precisely when
\(a\) is even and \(c=1\).
\end{theorem}

\begin{lemma}\label{lem:fixed}
On a well-founded board with terminating upward deletion, a fixed response that
always wins partitions the board into incomparable pairs. Every minimal
layer obtained by successively removing all minimal elements is a union
of pairs.
\end{lemma}
\begin{proof}
A response cannot be above its attack. If strictly below, it could
have been played first to leave the same losing position, contradicting
the win of the responding player. Two attacks with a common response
must coincide. After either attack and its reply, the other attack must
be gone, since its reply is gone. By incomparability each attack therefore
precedes the other.

After the two moves \(f(x),f^2(x)\), the point \(x\) must likewise
be gone. Thus \(f^2(x)\preceq x\), and injectivity and descent give
equality. Playing a whole pair removes whole pairs, since a surviving
point needs its mate. If a minimal point had a nonminimal mate, the pair
of a strict predecessor of the mate would erase both, which is impossible.
Repeat after stripping each minimal layer.
\end{proof}

\topic{A two-round test.}
To check \(f\), it suffices to test legality on the first two turns of
the responding player. A later attack \(x\) survived each earlier pair
of moves separately. So \(f(x)\) survived each of them too, and the
first-turn test shows that \(x\) itself does not erase \(f(x)\).

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Section~\ref{sec:pair} supplies fixed responses after each odd winning
generator. Every even-offset win in Table~\ref{tab:main} is larger than
\(3a\). The first two layers then remain intact, of lengths \(a-c+1\)
and \(a\). Indeed, \([2a,3a)\) consists of sums of two generators,
and all points from \(3a\) on have a predecessor at distance \(a\)
in a higher layer than the first. For even \(c\) one length is odd.
For instance \(533\) at \((37,10)\) leaves layers of sizes 28 and 37.

For fixed second-player replies on the initial board both lengths
must be even, so \(a\) is even and \(c\) odd. Put \(k=a-c\).
The mate of \(2a\) must be \(2a+1\). Otherwise it is \(2a+j\)
with \(2\le j<a\), and both \(a+d-1,a+d\), \(d=\min(j,k)\),
precede it. Both would have to pair with \(a\), the sole predecessor
of \(2a\). Hence \(a\) pairs with \(a+1\). Playing the pair
leaves \(\max(c-2,0)\) points of the second layer, forcing \(c=1\).
Conversely at \(c=1\), pair consecutive points from the even number
\(a\) onwards. Each pair erases whole pairs.
\end{proof}

\startpg{Removing an initial part of the board}\label{sec:reduce}
Call a position \(\lost\) if the next player loses and \(\won\)
otherwise. To test a late opening we must account for every earlier reply.
It is enough to remember \emph{whether some earlier reply wins}. The point
is to have a test for this bit in terms of the part of the board we keep.

\topic{A reduction lemma.}
Keep points \(b+i\) for \(i\) in a specified set \(U\) of nonnegative
integers, and translate by \(-b\). Write \(Q\) for the survivors in these
coordinates. A bit \(e(Q)\) is set precisely when the player to move can
win outside the retained set. It can include an inherited exit from a
previous reduction. Define \(L\) on finite reduced positions by
\begin{equation}\label{eq:rec}
 L(Q)\quad\Longleftrightarrow\quad
 \neg e(Q)\quad\text{and}\quad
 \forall i\in Q,\ \neg L\bigl(Q\minus(i+S)\bigr).
\end{equation}
Here \(0\in U\) represents the ordinary move \(b\).

Suppose that on a class of positions closed under retained moves the
exit test is exact. Then \(L\) agrees with \(\lost\) throughout that class.
Indeed, deletion and translation commute, since
\((b+j)-(b+i)=j-i\). Split all options into the omitted and retained
ones, and induct on the number of survivors. At the infinite start each
individual move leaves a finite board, so the conclusion about retained
moves still holds. If the initial exit bit is zero, this gives the complete
opening list.

When a reduction omits a strip at or above \(b\), we use its
exit test with both the prefix and the omitted strip intact. The strips
below lie in \([b,b+a)\), so a retained move cannot touch them.
After a strip attack the defender must have either an inherited exit
or a winning reply below \(b\). This is the separate obligation
\code{Local.strip} in \code{Freeze.lean}. In either case the attacker
has left a win. Thus \code{Local.gate} can discard strip attacks
before applying the test on the retained board.

\topic{Silent cuts.}
A cut \(b\) is \emph{silent} if no move below \(b\) wins on
\emph{any} downward-closed board containing the entire available prefix
below \(b\). For \(b\ge2a\), the residual game starts on all of
\(\nn=\{0,1,\ldots\}\) with the same differences \(S\) and exit bit zero.
If the latter game has a positive silent cut \(t\), a winning move \(x\)
on it would give a smaller winning move \(x-t\) on the same board.
Descent excludes all wins.

\begin{figure}[ht]
\centering\small
\band{ice}{145pt}{black}{original prefix below \(b\)}%
\band{sky}{105pt}{black}{\(b,\ldots,b+t-1\)}%
\band{mint}{178pt}{black}{\(b+t,\ b+t+1,\ \ldots\)}\\[3pt]
\makebox[145pt]{}\band{sky}{105pt}{black}{\(0,\ldots,t-1\)}%
\band{mint}{178pt}{black}{\(t,\ t+1,\ \ldots\)}\\[3pt]
\makebox[250pt]{}\band{mint}{178pt}{black}{\(0,\ 1,\ \ldots\)}
\caption{Two silent cuts. Each row keeps all the legal options to the
right after translating. On the last two rows the ambient board is the
same consecutive ray.}
\label{fig:silent}
\end{figure}

When both endpoints of the generating interval are even, the ray loses
by direct pairing. Every odd element of \(S\) has both neighbors in
\(S\), by changing an odd summand. Thus playing \(2j,2j+1\) erases
whole such pairs. Figure~\ref{fig:silent} is useful when this pairing fails.

\startpg{Why a progression occurs}\label{sec:odd}
For even \(c\ge10\) and odd \(a\), the last progression in
Table~\ref{tab:main} holds from \(a=3c+1\) onwards.
Table~\ref{tab:slides} gives the reductions in this range. Each retains
all nonnegative coordinates apart from the gap shown.
The three strip proofs are assembled in \code{CheckGrowing.stages}
from \code{ArchSpanFinal}, \code{MiddlePass} and \code{UpperPass},
in order. The tests apply initially and after retained moves.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.2}
\caption{Successive origins and omitted coordinates for odd \(a\).
The desired openings have final coordinates \(3,5,\ldots,c-1\).}
\label{tab:slides}
\vspace{5pt}
\begin{tabular}{@{}llll@{}}
\hline
\head{Advance}&\head{New origin}&\head{Gap}&\head{At \((37,10)\)}\\\hline
\(8a-c\)&\(8a-c\)&\([a+2-2c,a+1-c)\)&\(286,\ [19,28)\)\\
\(4a-3\)&\(12a-c-3\)&\([a-c,a-1)\)&\(431,\ [27,36)\)\\
\(3a-c-2\)&\(15a-2c-5\)&\([a+4-2c,a-3)\)&\(530,\ [21,34)\)\\\hline
\end{tabular}
\end{table}

Write \(p_i\) for the presence bit at coordinate \(i\), and
\(n(I)\) for the number of survivors in \(I\). The first exit
bit is always zero. The second is set exactly when
\[
 p_{a-1}=1\ \land\
 \bigl(p_0=0\ \lor\ (p_1+p_2=1\ \land\ p_a=p_{a+1}=0)\bigr).
\]

\topic{The last test.}
Let \(u\) encode the three bits at \(0,1,2\) and \(v\) the six at
\(a-3,\ldots,a+2\), least significant first. Set the exit bit if
\begin{equation}\label{eq:mark}
 n([0,c])\equiv n([a+2,a+c])\equiv0\pmod2
 \qquad\text{or}\qquad (u,v)\notin D .
\end{equation}
Three alternatives define membership in \(D\).
\begin{itemize}\setlength{\itemsep}{1pt}
\item \(u=6\) and \(v\in\{3,5,6\}\).
\item \(u\) odd and \(v\in\{11,13,14\}\).
\item \(u\) odd, \(v\bmod8\in\{1,2,7\}\), and at least one of
\(u=7\), \(\lfloor v/8\rfloor=1\), or
\((u,\lfloor v/8\rfloor)=(3,2)\).
\end{itemize}

\topic{The parity calculation.}
Play at \(t\in[3,c]\). The attack removes \(t\) and the suffix starting
at \(a+t\) in the second interval, leaving counts \(c\) and \(t-2\). The bits still give \((7,63)\in D\). Thus every
even \(t\) fails at once. In our example, \(534=530+4\) exposes a
lower win. An odd \(t\) passes the test, which still leaves every
subsequent move to check.

At \((37,10)\) the counts and bits alone would miss the reply
to \(551\). Both counts stay odd and all nine bits remain set.
The move hits the omitted strip at its first point, \(551-530=21\),
so the frozen-board test no longer applies. The unique winning reply
is \(486\).

\topic{One odd size earlier.}
At \(a=3c-1\) the first reduction still applies. The second retains
\([0,c+1)\cup[a-1,\infty)\) and the exit test changes.
The winning coordinates here are already \(3,5,\ldots,c-3\)
by \code{ReadStrand.lean}. Adding back \(12a-c-3\) gives
\[
 12a-c,\ 12a-c+2,\ \ldots,\ 12a-6 .
\]
Thus \(3c+1\) is the least odd starting size for this progression. At offset ten
the three wins \(338,340,342\) at size 29 give way to
\(443,445,447,449\) at size 31.

\startpg{A strategy inside the last region}\label{sec:reply}
Take \(c\ge10\) even and \(a\ge3c+1\) odd. Write \(b=15a-2c-5\) and
\(d=a+4-2c\). Fix an odd \(3\le t<c\).
Subtracting \(t+S\) from the final board of Table~\ref{tab:slides}
leaves precisely
\begin{equation}\label{eq:triple}
 ([0,d)\minus\{t\})\ \cup\
 [a-3,a+t)\ \cup\ [2a+1+t-c,2a+t).
\end{equation}
Pair successively from the left within each of
\[
 [3,t),\quad [t+1,c),\quad [2a+1+t-c,2a),\quad [2a+1,2a+t).
\]
Their lengths are even. The interval \([a+3,a+t)\) also stays in
whole pairs but an attack there exposes an earlier win.

\begin{figure}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
First &\band{sky}{56pt}{black}{0,1,2}\band{hot}{26pt}{white}{3}%
\pairbar{mint}{4,5}\pairbar{cream}{6,7}\pairbar{mint}{8,9}%
\band{sky}{106pt}{black}{10--20}\\[3pt]
Second &\band{sky}{113pt}{black}{34--39}\\[3pt]
Third &\pairbar{mint}{68,69}\pairbar{cream}{70,71}\pairbar{mint}{72,73}%
\band{sky}{34pt}{black}{74}\pairbar{cream}{75,76}
\end{tabular}
\caption{The move \(533=530+3\) at \((37,10)\). The dark cell is gone.
Each green or yellow cell gives a pair. The blue cells use the
special replies in Table~\ref{tab:replies}.}
\label{fig:reply}
\end{figure}

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.12}
\caption{Responses while the pairs are maintained. A coordinate in an
interval must still be present. The last three lines leave the paired family.}
\label{tab:replies}
\vspace{5pt}
\begin{tabular}{@{}lll@{}}
\hline
\head{Attack}&\head{Reply or exit}&\head{Example in original coordinates}\\\hline
Paired point & Its mate & \(606\to605\)\\
\(0,2\) or \([a-3,a)\) & Bit test in~\eqref{eq:mark} & \(532\to496\)\\
\([a+2,a+t)\) & Count test in~\eqref{eq:mark} & \(569\to504\)\\
\(1,\ 2a\) & Each other & \(531\leftrightarrow604\)\\
\([c,d)\) & \(a\) & \(540\to567\)\\
\(a,\ a+1\) & \(c+2\) & \(568\to542\)\\\hline
\end{tabular}
\end{table}

Playing a pair preserves the other pairs or erases both members. This
follows from~\eqref{eq:adj}. For example, in \([3,t)\) the smaller
point of each pair is odd, so cuts in the second row preserve alignment.
The bottom and middle counts in~\eqref{eq:mark} stay even and odd
respectively. Figure~\ref{fig:reply} shows why the final pair can give
the answer \(605\) in Section~\ref{sec:example}.

The remaining obligations in Table~\ref{tab:replies} are to prove
loss in the two families reached by the last three lines, for all prior
paired deletions. These are the special and boundary cases of
\code{LayoutExit.lean}. Induction on the remaining size then proves
sufficiency. For necessity, the strip \([d,a-3)\) is already excluded.
The exit test and dominance by \(3,c-1\) leave only \([c+1,d)\), \([a,a+2]\) and \([2a,2a+2]\)
besides the winners. \code{EdgePass.lean} excludes these three intervals.

\startpg{Two wins in adjacent rows}\label{sec:even}
Let \(c\ge8\) and \(a\ge4c-2\) both be even. Set
\[
 O=15a-4c-1,\qquad p=c-4,\qquad n=a+8-3c,\qquad B=O-p.
\]
The least win is \(O\). Its translate \(O+a\) is excluded by
dominance. The point immediately before that translate is the second
win. Here are the two tests behind the reduction in this case.

\topic{The first cut.}
On a closed board with its available prefix below
\(N=12a-3c-1\) intact, a move below \(N\) wins if and only if some
interval
\begin{equation}\label{eq:window}
 N+[a+1-c-j,a-j),\qquad j=1,3,\ldots,c-5,
\end{equation}
has an even number of survivors. This is an existence test.
Every interval initially has odd length. Together they cover
\(N+[a+6-2c,a-1)\). A first play there changes one point of
a tested interval and thus gives the opponent a winning reply.
Other plays from \(N\) onwards leave the strip alone. For example,
at \((38,10)\) the three intervals are \([453,462),[451,460)\)
and \([449,458)\). Removing \(455\) activates all three tests.
The winning replies are \(382,384,386\).

\topic{The second cut.}
Advance by \(3a+4-2c\) to \(B\). Keep the points
\(B+[0,p+n)\) and \(B+[a-3,\infty)\). Let \(x_i,w_i\) denote
presence at \(B+i,B+a+i\). With the omitted strip and prefix intact,
an earlier win exists precisely when some \(1\le t\le p\) satisfies
\[
 t+w_{-3}+w_{-2}\equiv1,\qquad
 \sum_{i=0}^{t-1}w_i\equiv0,\qquad
 \sum_{i=0}^{t-1}x_i\equiv w_{-1}\pmod2.
\]
On the full board the first two tests require opposite parities of
\(t\). Removing \(B+a\) allows \(t=1\). At \((38,10)\) this
is \(561\), with replies \(486,488,490\). The move \(545\)
changes none of the displayed bits but attacks the omitted strip.
Its sole winning reply is \(478\). For the entire strip,
\code{Isle.lastStep} in \code{IGuards.lean} invokes \code{Calm.strip}.

\begin{figure}[ht]
\centering\small
\begin{tabular}{@{}ll@{}}
Near \(B\)&\band{ice}{63pt}{black}{523--528}\band{sea}{35pt}{white}{529}%
\band{ice}{93pt}{black}{530--544}\band{rose}{93pt}{black}{545--557}%
\band{ice}{63pt}{black}{558--560}\\[3pt]
Near \(B+a\)&\band{ice}{63pt}{black}{561--565}\band{sea}{35pt}{white}{566}%
\band{sky}{155pt}{black}{567--595}\band{ice}{94pt}{black}{596--604}
\end{tabular}
\caption{The two wins \(529,566\) at \((38,10)\). The omitted interval
\(545\)--\(557\) exposes earlier replies. The move \(529\) answers all
of \(567\)--\(595\) and everything from \(605\) onwards.}
\label{fig:even}
\end{figure}

The remaining proof checks that \(B+p\) and \(B+a+p-1\)
leave losses, and gives replies in the two gaps of \(O+S\) and below
\(O\). Figure~\ref{fig:even} separates the omitted interval from the
points excluded by dominance. The second gap still requires a separate
argument even after both wins are known.

\startpg{Second-player wins and the threshold}\label{sec:sharp}
The obstruction to an earlier threshold comes from a board on which
the \emph{second} player wins. Table~\ref{tab:cuts} gives the cuts used
for this and for the empty entries of Table~\ref{tab:main} from offset
four onwards. A number in the last column is a silent cut on the
translated ray. Where the ray admits consecutive pairing we instead
use that strategy directly.

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.19}
\caption{Sufficient cuts. The last row concerns the size immediately
before the uniform threshold. None of the cuts is asserted to be minimal.}
\label{tab:cuts}
\vspace{5pt}
\begin{tabular}{@{}llll@{}}
\hline
\head{\(c\)} & \head{\(a\)} & \head{Cut on the original board} &\head{Ray}\\\hline
\(4\)&odd, \(a\ge13\)&\(8a-4\)&\(3a-3\)\\
\(4\)&even, \(a\ge14\)&\(10a-11\)&pair\\
Odd, \(c\ge5\)&even, \(a\ge4c-2\)&\(7a+2c-7\)&\(2a+c-4\)\\
\(8\)&odd, \(a\ge31\)&\(20a-21\)&\(3a-7\)\\
\(8\)&\(29\)&\(639\)&\(80\)\\\hline
Even, \(c\ge6\)&\(4c-4\)&\(13a-2c+1\)&pair\\\hline
\end{tabular}
\end{table}

For odd \(c\ge11\) the original cut follows from a common argument
which also covers \(a=4c-4\). At \(c=5,7,9\) the proof checks each
offset with a finite-state calculation. At \(c=5\) there is a second cut \(9a+4\).
Adjoining the intact prefix below \(7a+3\) lifts a closed ray position
to a closed position on the original board. Silence at \(7a+3\) therefore
transfers the second cut to the ray at \(2a+1\). At \(c=8,\ a=29\) the general
odd-size construction is replaced by two steps of sizes \(224\)
and \(415\). The number 639 bounds the discarded prefix. The second player
wins this game.

\topic{The first offsets.}
At \(c=1\) use consecutive pairs for even \(a\). At \(c=2\),
\(F=2a-1\) is the largest gap and exactly one of \(d,F-d\)
belongs to \(S\) for \(0\le d\le F\). After any opening \(x\),
the point \(x+F\) survives and is a maximum in the semigroup order.
For \(y<x\), \(F-(y-x)>F\) lies in \(S\). For a survivor \(y>x\),
\(y-x\) is a gap, so \(y-x\le F\) and again \(F-(y-x)\in S\).
A finite nonempty safe board with a maximum is \(\won\). Remove
the maximum if doing so leaves a loss. Otherwise the winning move
on that smaller board erases the maximum as well.
The even \(a\), \(c=3\) case uses the block decomposition
of~\cite[Proposition 5.4]{gmk} with the replies checked on both the
initial and translated boards.

\topic{Sharpness.}
For every even \(c\ge6\), Table~\ref{tab:main} predicts a first-player
win at even sizes. At \(a=4c-4\) the last row of Table~\ref{tab:cuts}
contradicts that prediction. Thus \(4c-3\) is least for the eventual
winner and for the opening list, considering both parities together.
At \((36,10)\) the cut is \(449\). The next two sizes have the wins
shown in Section~\ref{sec:example}.

\startpg{What a finite calculation proves}\label{sec:finite}
At \(c=6\) the winning opening is unique, even though its coefficient
in \(a\) changes with parity. For odd \(a\ge15\) it is \(11a-8\).
For even \(a\ge22\) it is \(16a-26\). In each case dominance
disposes of every point at least \(2a\) beyond the proposed win.
The remaining range grows with \(a\), as do the positions reached
after the opening.

\topic{Column heights.}
Write a positive point as \(qa+i\), \(0\le i<a\). In a finite
down-set the survivors in each column extend from the first available
row to just before the first missing available row \(H_i\), since
\(a\in S\). The first available row is 1 for \(i\le a-c\), and
2 otherwise. Playing \(qa+i\) replaces \(H_j\) by
\(\min(H_j,q+C_i(j))\), where
\begin{equation}\label{eq:cap}
 C_i(j)=
 \begin{cases}
 0&j=i,\\
 2+[i-j<c]&j<i,\\
 1+[j-i>a-c]&j>i.
 \end{cases}
\end{equation}
Here brackets denote truth values. For instance when \(j<i\) the
difference \(2a+j-i\) is in the generating interval just when
\(i-j\ge c\). Otherwise one must go up one more row. Thus
\(H_j-\min_i H_i\) takes only the four values \(0,1,2,3\).

\topic{Checking an unbounded family.}
The finite-state approach used for one opening in~\cite{counterexample}
can check a whole range of openings. At fixed minimum height a
position becomes a word of length \(a\). A proposed loss language
must satisfy both directions of~\eqref{eq:rec}. In a domain without
exits each direction forbids a different error.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item An accepted board and one of its children are both accepted.
\item A rejected board has no accepted child.
\end{enumerate}
A transition must use the same input letter for the parent and the
possible moves. Otherwise a reply from a different board can enter
the calculation. In particular a move at row \(q\) changes the minimum
\(h\) to \(\min(h,q)\), so its output word need not use the parent's
normalization.

To cover arbitrary lengths one closes the set of reachable verification
states under a two-column step. The states include the obligations
for legal children. Closure under the step, together with the checks
at entry and exit, proves the recurrence for every number of repeats.
Induction on board size then identifies the computed losses.
For offset six the two infinite ranges start at 15 and 54, with
the sixteen even sizes from 22 through 52 checked separately.
The proof at \((20,6)\) instead uses the cut 249 of
Table~\ref{tab:cuts}.

\startpg{How many openings must be tested?}\label{sec:search}
Fix \(a\), allowing \(1\le c<a\) with \(4c\le a+3\). In the
terminology of the opening-size question in~\cite{gmk}, consider
the largest \emph{least} winning opening, taken over the offsets
at which a win exists. We can also ask for the last win of any kind.
The restriction on \(c\) matters in both questions.

\begin{corollary}\label{cor:caps}
Table~\ref{tab:max} gives both sharp bounds. An empty maximum is zero.
\end{corollary}
\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.15}
\caption{Extremal openings for \(4c\le a+3\) only.}
\label{tab:max}
\vspace{5pt}
\begin{tabular}{@{}llll@{}}
\hline
\head{Size}&\head{Largest minimum}&\head{Largest win}&\head{Attaining offset}\\\hline
Even \(a\ge22\)&\(16a-26\)&\(16a-26\)&6\\
Odd \(a\ge37\)&\(15a-22\)&\(15a-16\)&10\\
Odd \(21\le a\le35\)&\(11a-8\)&\(11a-8\)&6\\
Odd \(3\le a\le19\)&\(a\)&\(2a-1\)&1\\
Otherwise&0&0&none\\\hline
\end{tabular}
\end{table}
\noindent
Indeed the even-offset progressions in Table~\ref{tab:main} shift
to smaller endpoints as \(c\) increases. On the even side the second
win decreases from \(16a-34\), below the singleton at offset six.
The remaining comparisons give the stated bounds.

\topic{A short list for several games.}
Suppose \(C\ge10\) is even and \(4C\le a+3\).
Choose in advance a list of numbers containing at least one winning
opening for every winnable \(1\le c\le C\). Its minimum size is
\begin{equation}\label{eq:menu}
 \begin{cases}
 C/2-2,& a\text{ even},\\
 2+\min\{h\in\nn:C\le8\cdot2^h\},& a\text{ odd}.
 \end{cases}
\end{equation}

For even \(a\) the nonempty rows for distinct even offsets are
disjoint, by parity and strict decrease within each parity.
For odd \(a\) use \(a\) for the odd offsets and \(11a-8\) for six.
These two ranges are disjoint from each other and from the remaining
ones. Put \(d=(c-4)/2\) and \(z=(15a-10-x)/2\).
For even \(c\ge10\) the winning condition becomes \(d\le z\le2d\)
with \(z\) integral.

For each integer \(i\ge0\) with \(8\cdot2^i<C\), start a group
at \(c_i=8\cdot2^i+2\).
The upper endpoint \(z=c_i-4\) works through \(c=8\cdot2^{i+1}\).
The next group starts with lower endpoint \(z+1\).
Thus the starting intervals are pairwise disjoint and the construction
is optimal. At \(a=77,\ C=20\) one shortest list is
\(77,839,1133,1117\). Here \(1133\) covers \(10,12,14,16\)
and \(1117\) covers \(18,20\). At \(a=78\) the minimum is eight.

\section*{Concluding remarks}
At every even offset \(c\ge6\), lowering the common threshold by
one would misclassify the winner. The earlier transition at \(3c+1\)
for odd \(a\) and even \(c\ge10\) illustrates why thresholds for a
particular parity can behave differently.

The theorem leaves open a uniform classification of winning moves
below \(4c-3\). It also leaves the fixed-number-of-generators
question of~\cite{gmk} separate. Fixing that number at \(k+1\)
sets \(a-c=k\), so the bound here would require \(3a\le4k+3\).
It then covers only finitely many sizes.

\clearpage
\section*{Verification}\label{sec:verify}
In Lean 4.36.0, \code{SpecSix.lean} builds \(S\) by addition and keeps zero.
\code{Wins} at \code{.B} means A wins with B to move. In \code{Physical.lean},
\code{Physical.move} and \code{Physical.loses} justify suppressing zero.
\code{Physical.equiv} identifies the winning openings.

In \code{ReadEvery.lean}, \code{CheckEvery.raw} gives the winner for either
turn, all openings and exactly which offsets satisfy the conjecture.
For even \(c\ge6\), \code{Interval.Atlas.sharp} in \code{AtlasFull.lean}
gives the least joint threshold for the winner and the full list.
For the earlier odd sizes see \code{CheckSix.exactStart},
\code{CheckGrowing.raw} and \code{CheckStrand.raw} (Table~\ref{tab:proofs}).

\begin{table}[ht]
\centering\small\renewcommand{\arraystretch}{1.13}
\caption{Proof files in \code{formal/} for the opening lists and their consequences.}
\label{tab:proofs}
\vspace{4pt}
\begin{tabular}{@{}ll@{}}
\hline
\head{Claim}&\head{Proof files}\\\hline
Odd sizes, Sections~\ref{sec:odd} and~\ref{sec:reply}&
\code{ReadGrowing.lean}, \code{Transport.lean}\\
Paired replies and exclusions&\code{LayoutExit.lean}, \code{EdgePass.lean}\\
Preceding odd size \(3c-1\)&\code{ReadStrand.lean}\\
Even sizes, Section~\ref{sec:even}&\code{ReadEven.lean}\\
Offsets \(3\) and odd \(c\ge5\)&\code{Tiny123.lean}, \code{ReadOddOffsets.lean}\\
Cuts at four and eight&\code{RotorFour.lean}, \code{TinyEight.lean}, \code{Eight29Done.lean}\\
Six and the boundary \(4c-4\)&\code{ReadSix.lean}, \code{ReadSharp.lean}\\
Fixed responses, Section~\ref{sec:fixed}&\code{ReadBlind.lean}, \code{PosetReplies.lean}\\
Table~\ref{tab:max} and~\eqref{eq:menu}&\code{ReadCaps.lean}, \code{ReadMenu.lean}\\\hline
\end{tabular}
\end{table}

\topic{Reproduction.}
Run \code{python3 -B replay.py} in \code{formal/} to check all proofs.
For the fixed responses alone, add \code{-{}-scope Fixed}.

\topic{A separate calculation.}
In \code{verification/}, run \code{python3 -B examples.py}
with a C11 compiler available. It generates sums and deletes translates. If \(r\) is
the least missing positive element of \(S\), each later survivor is \(r+d\)
for a gap \(d\). Playing below \(r\) reduces \(r\). Playing above it shrinks
the survivor set at fixed \(r\). At \((37,10)\) the four wins admit
\(2{,}140\) attacks and \(14{,}922\) winning replies, counted with their histories.
\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/interval-chomp-openings-v1.0.0}
\par\smallskip\noindent{\footnotesize\hfill\ttfamily\href{\releaseurl}{\releaseurl}\hfill\null\par}

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and
checking programs, ran the checks and drafted the paper.
Gemini and Claude contributed mathematical proposals and checks.
Gemini Neon reviewed the mathematics and presentation.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}